\documentclass[11pt,leqno]{amsart}
\PassOptionsToPackage{dvipsnames}{xcolor}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\usepackage{needspace,float,mathrsfs,xurl}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.1em}
\renewcommand{\arraystretch}{1.12}
\allowdisplaybreaks[1]

\colorlet{dark}{Ink}\colorlet{teal}{Teal}\colorlet{rust}{Rust}
\colorlet{blue}{Blue}\colorlet{mist}{PaleTeal}\colorlet{muted}{Ink!77}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\newcommand{\result}[2]{\hyperref[#1]{\ref*{#1}}\enspace\hyperref[#2]{p.~\pageref*{#2}}}
\newcommand{\bref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\one}{\mathbf1}\newcommand{\E}{\mathbb E}

\hypersetup{pdftitle={Sharp exchange exponents and simultaneous exchanges for Lorentzian polynomials},bookmarksdepth=2}
\title[Sharp exchange exponents]{Sharp exchange exponents and simultaneous exchanges for Lorentzian polynomials}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}
\begin{abstract}
For exchanges of length $s$, let $b_s=(s-1)\log2/\log s$. Answering Question 8.7 of Baker, Huh, Kummer and Lorscheid, we prove that the optimal exponent is $q b_s$ for weak triangular input of parameter $q$ and $1+b_s$ for Lorentzian input. The second bound needs only Rayleigh quadratic links. For either optimal exponent $P$ the sharp multiplier at exponent $p>0$ is $s^{(P-p)_+}$. A multiaffine law that is Rayleigh in every field admits exponent two at every length. A sharp entropy inequality for a directed edge gives both exponents and survives arbitrary dependence between coordinates. We characterize the positive tables of normalized mixed derivatives and obtain the sharp two-block constant $2^{ab}$ for blocks of sizes $a,b$. For simultaneous basis exchanges the corresponding capacity multiplier is $2^{ab}/\binom{a+b}a$. For arbitrary partitions we prove a weighted coefficient inequality with a sharp local constant. It bounds the remaining allocation loss by $2.505^{s-1}$ uniformly in the number and sizes of the blocks. At each finite remaining degree we compute the optimal weighted cost and obtain a further polynomial saving for a fixed number of groups. Even with a separate rule on each labelled basis, preserving the one-label entropy bound in every field permits only a power of one input up to fields and scale.
\end{abstract}
\maketitle
A four-point relation compares three products. Exchanging one element between two disjoint bases of size $s$ introduces $s$ competing products. The cost of passing from four points to $2s$ points is determined by a two-letter entropy inequality. For a single exchange the sharp exponent grows as $s/\log s$. When an entire block is prescribed a different quantity enters, the number of pairs of positions separated by the block.

This distinction also constrains attempts to improve an exchange inequality by combining several weight systems. Already on four sites, compatibility with parallel classes and the weak relations forces every nonconstant universal coefficient rule to take a power of just one input.

\begingroup\small\linespread{.94}\selectfont\tableofcontents\par\endgroup
\par\newpage
\phantomsection\pdfbookmark[1]{Table of results}{results}
\begin{center}
\textsc{Table of results}
\end{center}
\begingroup\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.17}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.14\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Result, proof\\
\midrule
Weak triangular relations at $q$, with $s$ possible exchanges & The optimal exponent is $q b_s$, where $b_s=(s-1)\log 2/\log s$. & \result{exchange}{L7p3}\\[3pt]
Lorentzian coefficients or Rayleigh quadratic links & The optimal exponent is $1+b_s$. One can count only the feasible exchanges. & \result{exchange}{L7p4}\\[3pt]
Different coefficient rule at every labelled basis & Preserving exchange on every support forces a power of one input up to fields and scale, including power zero. & \result{labelled}{proof:labelled}\\[3pt]
A directed edge on $s$ labels & The sharp bound on the loss of orientation holds also for dependent strings. & \result{edge}{L7p2}\\[3pt]
Two blocks of $a,b$ directions & The mixed derivative bound has sharp factor $2^{ab}$. For the exchange capacity the factor is $2^{ab}/\binom{a+b}a$. & \result{mixed}{proof:mixed}\\[3pt]
Any prescribed partition & Weighted coefficient extraction bounds the allocation cost by $\gamma^{s-1}$ with $\gamma<2.505$. & \result{many}{prices}\\[3pt]
Fixed remaining degree & The optimal weighted cost gives a polynomial saving for a fixed number of groups. & \result{finiteallocation}{proof:finiteallocation}\\[3pt]
\bottomrule
\end{tabularx}\par\endgroup
\medskip

\section{Local inequalities and long exchanges}
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[>=Latex,font=\small,line join=round,line cap=round]

\foreach \x/\u/\v/\cc in {0/1/1/blue,4.9/1/0/teal,9.8/0/1/rust}{
\begin{scope}[xshift=\x cm]
\foreach \i/\a/\b in {1/0/0,2/3/0,3/3/2,4/0/2}
{\fill[dark](\a,\b)circle(1.7pt) node[shift={(\a*0.15-.22,\b*.2-.2)}]{$\i$};}
\draw[muted!40] (0,0)rectangle(3,2) (0,0)--(3,2)(0,2)--(3,0);
\ifnum\u=1 \ifnum\v=1
\draw[blue,very thick](0,0)--(3,0)(0,2)--(3,2);\node at (1.5,-.81){$P_1$};
\else \draw[teal,very thick](0,0)--(0,2)(3,0)--(3,2);\node at (1.5,-.81){$P_2$};
\fi\else \draw[rust,very thick](0,0)--(3,2)(3,0)--(0,2);\node at (1.5,-.81){$P_3$};\fi
\end{scope}}
\node at (6.4,2.99){$\displaystyle (\epsilon,1,1),\quad(1,\epsilon,1)
\quad\longmapsto\quad(\epsilon^\alpha,\epsilon^\beta,1)$};
\end{tikzpicture}
\caption{The three perfect matchings give the three quartet products. Two inputs can each suppress a different matching. A coefficient rule using positive powers of both inputs would then leave only the third product in the limit, contradicting the triangle inequality at every finite parameter. See Theorem~\ref{universal}.}\label{firstpic}
\end{figure}

Use the factorial convention $F(z)=\sum_\alpha w(\alpha)z^\alpha/\alpha!$ with nonnegative weights at one total degree. The support is M-convex. Thus each excess coordinate of one support vector relative to a second admits a deficit coordinate at which both unit exchanges stay in the support. A homogeneous polynomial is Lorentzian if in addition every quadratic partial derivative has Hessian with at most one positive eigenvalue. We use the equivalence and closure results of Brändén and Huh \cite{bh}. Variables of degree at most one give the multiaffine case.
Work with slots, so different occurrences of the same label have different indices. After a common pinned prefix, let $X,Y$ each have $s$ slots and distinguish $e\in X$. Write

\[
L=w(X)w(Y),\quad A_j=w(X-e+j),\quad B_j=w(Y-j+e),\quad P_j=A_jB_j.
\]

The common prefix is included in each evaluation. A missing entry is zero.
For the weak test each quartet of free slots with a common prefix gives three products from pairing the four slots. Their $1/q$ powers must satisfy the triangle inequalities. For weak triangular input on support $J$, the common prefix dominates the coordinatewise minimum of $J$. The prefix counted once together with both lists must fit under the coordinatewise maximum of $J$, as in \cite[Section 8]{bhkl}. A quadratic Rayleigh test asks that $\partial_i F\,\partial_j F\ge F\,\partial_i\partial_j F$ for distinct variables at every positive field on the multiaffine slot link. The link uses distinct positions, with colours allowed to repeat. The explicit inequality is (8) below.

\begin{theorem}[Sharp exchange exponents]\label{exchange}
Let $b_s=(s-1)\log2/\log s$ for $s\ge2$. At length $s$,
\[
L^{1/P}\le\sum_{j\in Y}P_j^{1/P},\qquad
 P=\begin{cases}q b_s&\text{weak }\mathbb T_q,\\
 1+b_s&\text{Lorentzian or all quadratic slot links Rayleigh.}\end{cases} \tag{1}
\]

For Lorentzian input the conclusion permits arbitrary lists of positions, including coincident labels.

Both exponents are optimal. One may replace $s$ by the number of nonzero $P_j$ when this number is at least two. A sole nonzero product is at least $L$. At length $s\ge3$ with all products positive, the Lorentzian inequality is strict.
\end{theorem}
In particular every degree-$d$ Lorentzian polynomial with $d\ge2$ satisfies the strong relations at
\[
 1+\frac{(d-1)\log2}{\log d}.
\]
Indeed $b_s$ increases and no list is longer than $d$. This answers both the M-convex and matroid versions of \cite[Question 8.7]{bhkl}. Uniform matroids on $2d$ elements already force the displayed universal parameter. On an individual support the number of feasible partners can reduce it further.

The sharp root-sum estimate in \cite{ely} bounds $L$ by $2^{s-1}/s$ times the square of the sum of the square roots of the $P_j$. It also gives the sharp sum and maximum estimates. The change of exponent in (1) makes the multiplier one. The distinction matters for unequal alternatives, for which the power-mean inequality alone cannot pass from the root-sum estimate to (1). We include the lower examples with their normalization in Section~\ref{L7p4}.

The sharp constants arise from the entropy lost by forgetting the orientation of an edge. Write $U=\{X,Y\}$ for the unordered version of two distinct random labels. Entropies use natural logarithms.

\begin{theorem}[Orientation of a random edge]\label{edge}
On $s\ge3$ labels, for every directed edge law with $\Pr(X=Y)=0$,
\[
\boxed{\quad H(X\mid U)\ \le\ b_{s-1} I(X;Y)+(b_s-b_{s-1})H(Y).\quad} \tag{2}
\]

Both coefficients are sharp with the other fixed. The bound continues to hold for arbitrarily dependent strings with the unordered pair reported in each position.
\end{theorem}
We prove the entropy bound through a norm inequality that can also be applied directly to the rows of the exchange problem. We then derive the simultaneous estimates by comparing the different quadratic tests at one field.
\section{The inequality on two vectors}\label{L7p1}

\begin{lemma}[Two vectors]\label{norm}
Set $k=b_{s-1}$, $K=b_s$, $Q=1+1/k$, $r=K/k$, $D=2^{Q-1}$ and $C=D-1$. In particular $D=(s-1)^{1/(s-2)}$ and $s^{r-1}=D(1-1/s)$. For nonnegative vectors on $s$ letters,

\[
\left(\sum_{i<j}(x_i y_j+x_j y_i)^Q\right)^{1/Q}
\ \le\ \|x\|_Q\,\|y\|_{Q/r}. \tag{3}
\]
\end{lemma}
For $1<Q\le2$ one has $(u+v)^Q\le u^Q+v^Q+2C(uv)^{Q/2}$. For $Q<2$ the difference on subtracting the two pure powers is a positive multiple of
$\int_0^\infty (1-e^{-tu})(1-e^{-tv})t^{-Q-1}\,dt$, by two differentiations or scaling. At fixed $uv$ each integrand is largest at equality since $\log(1-e^{-e^z})$ has decreasing derivative $e^z/(e^{e^z}-1)$. At $Q=2$ use expansion.

Write $w_i=y_i^Q/\sum y_j^Q$, $p=1/r$, $d=\|w\|_p-1$, and $a_i=x_i^{Q/2}$. The binary bound reduces (3) to

\[
C\Big(\sum_i a_i\sqrt{w_i}\Big)^2\le\sum_i(d+D w_i)a_i^2. \tag{4}
\]

A single atom is immediate. Otherwise $d>0$, and by Cauchy–Schwarz (4) is equivalent to
$C\sum_i w_i/(d+D w_i)\le1$. We prove strictness unless $w$ is uniform on all $s$ letters. For uniform $w$, equality requires $a$ constant. Thus for nonzero inputs equality in (3) occurs precisely for constant vectors or for a single atom of $y$ disjoint from the support of $x$.

\subsection{The estimate away from a large atom}

Write $t=r-1$, $\gamma=t/r$, $V=s^t$, $A=rV^\gamma$, $B=1+tV$. Choose
$\epsilon_0=31/100,18/100,11/100$ for $s=3,4,5$ respectively and $1/(2s)$ thereafter. Suppose $\max w_i\le1-\epsilon_0$. By the tangent inequality for $z^r$ at $s^\gamma$,

\[
d\ge\sum_{w_i>0} w_i g(\sqrt{w_i})^2,\qquad g(u)=\sqrt{A u^{-2\gamma}-B}.
\]

On $0<u\le h=\sqrt{1-\epsilon_0}$ this function is real and lies above its tangent at $u_*=1/\sqrt s$,

\[
\ell(u)=\sqrt{V-1}-\frac{tV\sqrt s}{\sqrt{V-1}}(u-u_*).
\]

Here are the scalar checks used in this step and below. They are justified at the end.

\[
(1+\gamma)rV>(1+2\gamma)B,\qquad
 Ah^{-2\gamma}-B>\max(0,\ell(h))^2,\qquad t(s-1)<1. \tag{5}
\]

Indeed $g''$ has the sign of $(1+\gamma)A u^{-2\gamma}-(1+2\gamma)B$. Convexity holds through the contact point. In the possible final concave interval the difference from the tangent has its minimum at an endpoint.

In (4) normalize $\sum_i a_i\sqrt{w_i}=1$, ignoring the trivial zero case. Set $\theta_i=a_i\sqrt{w_i}$ and $v=\sum\theta_i^2\ge1/s$. Sums involving $g$ omit zero weights. Cauchy–Schwarz gives
$d\sum a_i^2\ge(\sum\theta_i g(\sqrt{w_i}))^2$. Take the tangent of the square at $\sqrt{V-1}$, use $\sum\theta_i\sqrt{w_i}\le\sqrt v$, then the tangent of the square root at $1/s$. The result is

\[
d\sum a_i^2\ge V-1-2tV\sqrt s(\sqrt v-1/\sqrt s)
 \ge V-1-stV(v-1/s)\ge C-Dv.
\]

Here $stV<D$ by (5). Equality requires $v=1/s$ and $\sum\theta_i\sqrt{w_i}=\sqrt v$, forcing $w$ uniform.

\subsection{The estimate at a large atom}

Let $\max w_i=1-e>1-\epsilon_0$. Put $z=d/e$. The other entries divided by $e$ form a probability with maximum $m$. Define

\[
Z(e,m)=\frac{\big((1-e)^p+e^p(m^p+(1-m)^p)\big)^r-1}{e}.
\]

Subadditivity of the $p$th power gives $z\ge Z(e,m)\ge Z(e,1)$. At fixed $m$, $Z$ decreases with $e$ by concavity of the positive $p$-quasinorm on the positive orthant, applied to the chord from zero in the parameter $e$. This concavity follows by normalizing each vector to quasinorm one and using concavity of the $p$th power. At fixed $e$ the minimum over an interval of $m$ occurs at an endpoint.

By concavity of $u/(z+Du)$, the left side of the rational test after (4) is at most $C(1/D+1/(z+D/(s-1)))$. For $s\ge6$ we use

\[
Z(\epsilon_0,1)+D/(s-1)>CD. \tag{6}
\]

This makes the bound strictly smaller than one. For $3\le s\le5$, keep the largest remaining atom separate. The upper bound becomes

\[
C\left(\frac1{D+ze/(1-e)}+\frac m{z+Dm}
      +\frac{1-m}{z+D(1-m)/(s-2)}\right). \tag{7}
\]

At fixed $z$ it decreases with $e$ and with $m\ge1/(s-1)$, by the decreasing derivative of $u/(z+Du)$. It also decreases with $z$.

\subsection{Verification of the scalar bounds}

For $s\ge128$, write $a=\log D=\log(s-1)/(s-2)$, $L=\log V=a+\log(1-1/s)$. Then

\[
\frac{1-1/\log s}{s-2}\le t=\frac{L}{\log s}<\frac1{s-1}.
\]

The lower bound uses $\log(1-1/s)\ge-1/(s-1)$. The upper bound uses $(s-1)^2\log(s/(s-1))>\log s$. For the first check in (5), the difference of the two sides is $(1+2\gamma)(V-1)-\gamma rV$ and $1-e^{-L}\ge L/(1+L)>t$. The zero of $\ell$ is at most $(1+\log s)/\sqrt s<h$. Also
$A h^{-2\gamma}\ge1+t+tL+t/(2s)$, whereas $V-1-L\le e^L L^2/2<1/(2s)$. For the last inequality use $e^L<2$ and $2s(\log s)^2/(s-1)^2<1$, decreasing for $s\ge128$.

Convexity of the $r$th power and $(1-e)^p\ge1-e$ give $Z(e,1)\ge t\log(1/e)$. Since $L+D/(s-1)\ge a$, (6) follows from
\[
CD-a\le\tfrac32 e^{2a}a^2 < t\log2.
\]
The first bound follows by integrating $e^u$ from $a$ to $2a$ and subtracting $a$. For the second use $e^{2a}<6/5$ and
$(9/5)(\log s)^2/(s-2)<(1-1/\log s)\log2$, true at 128 with left side decreasing and right side increasing.

For $3\le s<128$ the accompanying interval certificate \texttt{anc/edge\_bounds.py} verifies (5) and, where used, (6) using Arb at 160 bits. For (7) split $[1/(s-1),1]$ into 40 equal intervals and $[0,\epsilon_0]$ into 16 equal intervals if $s=3$ and one otherwise. In each rectangle use the lower endpoints in (7) and test both values of $Z$ at the upper $e$ and the two endpoints in $m$. The monotonicity just proved covers the entire rectangle. For the rectangles used in (7) the smallest separation from one exceeds 0.013. All decisions use interval comparisons. Only the printed margins are rounded.

\section{Entropy, including dependent strings}\label{L7p2}
Apply (3) with $x_i=\Pr(X=i)^{1/Q}$ and $y_j=\Pr(Y=j)^{r/Q}$. In the sum on the left, apply the log-sum inequality first to the law of $U$ and then, inside each term, to the conditional orientation. This gives

\[
0\ge H(U)+QH(X\mid U)-H(X)-rH(Y).
\]

This is (2). Conversely, applying (2) to the maximizing Gibbs distributions in those two log-sums proves (3). For arbitrary $x,y$ with the right norms one, the corresponding cross entropies dominate the marginal entropies. Uniform directed edges attain equality, so reducing either coefficient of (2) with the other fixed is impossible. The equality cases follow from (3) and equality in both log-sums. They are the uniform directed edge and a deterministic $Y$ with any law of $X$ avoiding it.

Let $X,Y$ now be strings, with $X_i\ne Y_i$ in each position. Report the sequence $U_i=\{X_i,Y_i\}$. Inequality (2) holds for the whole strings with this report, under any dependence between positions. Indeed, write the inequality as
$(k+1)H(X,Y)\le kH(X)+K H(Y)+H(U)$. Apply the single-letter bound conditionally on both pasts and use the chain rule. On the right, dropping the extra history can only increase each term. This also gives the bound conditionally on common side information. Independent uniform directed edges give sharpness for each string length.

\section{From a quartet to every length}\label{L7p3}

We prove Theorem~\ref{exchange}. Taking the $q$th root of each weight reduces weak input to parameter one. Keep $k,K,Q,r$ from Lemma~\ref{norm}.
\textbf{The local hypotheses.} Choose another slot $f$ of $X$. Set $u_j=w(X-f+j)$ and $F_{ij}=w(X-e-f+i+j)$ for $i\ne j$. The weak test is $w(X)F_{ij}\le u_i A_j+u_j A_i$. The other test is

\[
w(X)\sum_{i<j} F_{ij} t_i t_j
 \ \le\ \Big(\sum A_i t_i\Big)\Big(\sum u_i t_i\Big)
 \quad(t\ge0). \tag{8}
\]

This is the Rayleigh difference of the link at $e,f$. A Lorentzian link satisfies (8). Duplicating variables by pullback and then removing the nonnegative diagonal preserves the upper bound of one positive eigenvalue. For $w(X)>0$ the Schur complement of the $e,f$ block is nonpositive, giving (8) even for signed $t$. For $s=2$ the weak test proves (1) directly, and minimizing (8) divided by $t_1t_2$ gives the square-root inequality, with zero cases by limits.

\textbf{The shorter relations.} Suppose $s\ge3$ and $L>0$. Some $u_j>0$ by support exchange at $f$, using a common copy directly if available. With $h=k$ for weak input or $h=k+1$ for (8), pin $j$ in $X-f+j,Y$, exchange $e$ and multiply by $w(X)$. Induction gives

\[
(Lu_j)^{1/h}\le\sum_{i\ne j}(w(X)F_{ij} B_i)^{1/h}. \tag{9}
\]

The pinned prefix is enlarged and combined slot counts stay within the original capacities. For a zero left side (9) is automatic. In (8) a two-coordinate test by minimization gives $w(X)F_{ij}\le(\sqrt{u_i A_j}+\sqrt{u_j A_i})^2$. Thus either local hypothesis settles the case $u_j>0=A_j$ by (9) with exponent $h$. Slots with $A_i=u_i=0$ drop out. For $A_j>0$ put $z_j=u_j/A_j$ and $d_{ij}=w(X)F_{ij}/(A_i A_j)$. If no $P_j z_j$ is positive, apply (9) at any $z_j>0$ with $d_{ij}\le z_j$ on all contributing columns. In each reduction the smaller exponent suffices by monotonicity of positive power sums.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,line cap=round,line join=round]
\foreach \x/\a/\b/\other/\nm in {0/e/f/{X'}/{Start},5/e/j/{X'}/{Replace $f$},10/i/j/{X'}/{Exchange $e$}}{
\begin{scope}[xshift=\x cm]
\node[dark] at(1.6,2.33){\nm};
\draw[rounded corners=2pt,fill=mist,draw=teal](0,1.14)rectangle(3.2,1.96);
\draw[rounded corners=2pt,fill=blue!6,draw=blue](0,0)rectangle(3.2,.82);
\node[teal] at(.55,1.55){$\a$};\node at(1.6,1.55){$X'$};\node[rust]at(2.65,1.55){$\b$};
\node[blue] at(.55,.41){\ifnum\x=10 $e$\else $i$\fi};\node at(1.6,.41){$Y'$};\node[rust]at(2.65,.41){$j$};
\ifnum\x>0\draw[rust,densely dashed,thick,rounded corners=3pt](2.26,.07)rectangle(3.04,1.89);\fi
\end{scope}}
\draw[->,dark](3.37,1.54)--(4.83,1.54);\draw[->,dark](8.37,1.54)--(9.83,1.54);
\draw[->,dark](8.37,.41)--(9.83,.41);
\end{tikzpicture}
\caption{The auxiliary pair of bases in the middle has $j$ in common. Contract it to obtain a relation with one fewer free position. Its terms give $F_{ij}B_i$ on the right of (9), with $X'=X-\{e,f\}$ and $Y'=Y-\{i,j\}$.}\label{row}
\end{figure}

Normalize $a_i=P_i^{1/P}/\sum P_j^{1/P}$ and $\lambda=L/(\sum P_j^{1/P})^P$. A zero denominator with $L>0$ is excluded by the same reductions and (9). Work on active slots $P_i>0$, padded with zeros for (3). We have

\[
(\lambda z_j)^{1/h}\le\sum_{i\ne j}a_i^{P/h} d_{ij}^{1/h}. \tag{10}
\]

\textbf{Weak input.} Put $c_i=a_i^r$. Multiply (10) by $c_j z_j$, add and use $d_{ij}\le z_i+z_j$. Since $Q=1+1/k$,

\[
\lambda^{1/k}\sum c_i z_i^Q
 \le\sum_{i<j}c_i c_j(z_i+z_j)^Q\le\sum c_i z_i^Q .
\]

This is (3) with $x_i=c_i^{1/Q}z_i$, $y_i=c_i^{1/Q}$. The sum is positive.

\textbf{Rayleigh quadratic links.} Now $h=k+1$ and $P=K+1$. Put $Z=\sum a_i z_i>0$. By (8) with $t_i=a_i/A_i$, $\sum_{i<j}a_i a_j d_{ij}\le Z$. Multiply (10) by $x_j a_j^{1/h}$ with $\|x\|_Q=1$, $x\ge0$. Set $y_i=a_i^{K/h}=a_i^{r/Q}$. Hölder with conjugate powers $h,Q$ and then (3) give

\[
\lambda^{1/h}\sum_j x_j(a_j z_j)^{1/h}
 \le\sum_{i<j}(a_i a_j d_{ij})^{1/h}(x_i y_j+x_j y_i)
 \le Z^{1/h}.
\]

Maximizing the left side gives $\lambda\le1$. This calculation identifies the information required from the quadratic links. Only the positive orthant in (8) was used.

\textbf{Active alternatives.} In (1) one may replace $s$ by the number $m$ of positive products if $m\ge2$, and $L\le P_j$ if only one survives. Induct on the list length, using the strengthened statement on the right of (9). In the case $A_j=0<u_j$ the shorter relation has at most $m$ contributing columns. In the other cases with positive left side, $F_{ij}B_i>0$ implies $P_i>0$ once double zeros are dropped. The reduction with all $P_i z_i=0$ costs at most the exponent for $m$. For the remaining rows $j$ active, (9) uses at most $m-1$ positive columns. When $m\ge3$ apply the preceding proof with $s$ replaced by $m$. For $m=1$ a positive active row is impossible. For $m=2$ add the two linear inequalities $L z_j\le P_i d_{ij}$ after using $d_{12}\le z_1+z_2$ in the weak case or $d_{12}\le(\sqrt{z_1}+\sqrt{z_2})^2$ in the other. Explicitly, sum $z_j\le P_i d_{12}/L$ or sum their square roots, respectively. These arguments also cover one zero $z_j$.

\section{Sharp constants at all powers}\label{L7p4}

At any power parameter $p>0$ the best factor in $L\le M(\sum P_j^{1/p})^p$ with at most $s$ alternatives is

\[
M=s^{(P-p)_+}.
\]

The upper bound follows from (1) and power means. The factor one is forced by a product of rank-one choices with a unique possible partner. For $p<P$ the following two families on $U_{s,2s}$ prove sharpness.

\begin{itemize}
\item In the two-colour construction of Baker, Huh, Kummer and Lorscheid \cite{bhkl} give a basis with $j$ slots of the first colour weight $2^{q\binom j2}$. On taking $q$th roots each quartet has equal products or one twice the other two. Between the two whole colour classes all ratios $L/P_i$ equal $2^{q(s-1)}$.
\item For Lorentzian input use the family of Elyxuné \cite{ely}. Take $1<\rho<2$, $0<b<2-\rho$, $a=b\rho$, $h_j=a^{\binom j2}$. In the normalized convention above take $x^j y^{s-j}$ with weight $h_j$ and $u x^j y^{s-1-j}$ with weight $b^j h_j$. Drop $y^s$ and polarize $x,y$ on $s,s-1$ slots. Links differentiating $u$ have the binary sign by $a<1$. The other nonzero links before dropping $y^s$ are diagonally congruent to the symmetric matrix with rows $(0,b,1),(b,a,1),(1,1,1)$. The last Schur pivot works since $1-a-(b-1)^2>0$. Dropping the term decreases one diagonal and preserves M-convexity. Between $u$ with all $y$ and all $x$, distinguishing $u$, the coefficients of the four bases in $L,P_i$ are $1/(s-1)!$, $h_s/s!$, $1/s!$, $b^{s-1}h_{s-1}/s!$. Hence $L/P_i=s\rho^{s-1}\to s\,2^{s-1}$.
\end{itemize}

The same optimal exponent $1+b_s$ therefore holds for the larger class in (8). For a strict inclusion take two triples of labels with weight $5/3$ inside either triple and one across. The two group-constant eigenvalues of the hollow matrix are $10/3\pm3$, both positive. For anchors in one triple, write $u,v$ for the remaining masses of the two groups. The right side of (8) is $(5u/3+v)^2$, while the left is at most $(5/3)(uv+5v^2/9)$. For opposite anchors the bounds are $(5u/3+v)(u+5v/3)$ and $uv+5(u^2+v^2)/12$, respectively.

\section{Equality and the effect of testing every field}\label{L7p5}

Suppose $s\ge3$ and all products, including $L$, are positive. At equality in (1) all $P_i$ agree, since (3) forces the second vector to be constant. In each proof the first vector is then constant too, so for every $f$ the ratios $u_j/A_j$ are constant in $j$. In the second proof use the maximizing vector proportional to $(a_j z_j)^{1/Q}$. All rows are tight. Slot fields and a common constant can therefore normalize $w(X)=A_i=u_i=1$ simultaneously for every $f$. Use field one at $e$, $w(X)/A_i$ at $i\in Y$ and the common $u_i/A_i$ at $f$ before the overall normalization. This is a calculation on distinct occurrences. The tests used on sublists are invariant under these changes.

For weak input take roots first. The identity $F_{ij}=2$ for all pairs follows by summing the row bounds with positive weights. For Lorentzian input equality in Hölder and (8) forces $F_{ij}=c=2s/(s-1)$ for all pairs. We give the two consequences separately.

\textbf{Weak equality.} On these $2s$ slots put $G=X-e$. For $B\subseteq G$ write $j=|G\setminus B|$. There are positive numbers $h_B$ such that for $T,T'\subseteq Y$ of sizes $j,j+1$ respectively the normalized rooted array is

\[
w(B+e+T)=h_B,\qquad w(B+T')=2^j h_B .
\]

Within weak inputs this form is also sufficient by substitution in (1). Here is the necessity argument. Starting with $X$, replace any $f\in G$ by any $i\in Y$. Pin $i$ in both lists. The shortened relation is tight by (9), with all alternatives positive by $F_{it}=2$. At every stage with at least three free slots the same reasoning applies. In the original normalization, if $w(B+e+T)=b$ and each one-slot replacement of $e$ has value $2^j b$, then for any remaining $f$ the weights $w(B-f+e+T+i)$ are independent of $i$ by the constant ratio. The tight weak triangle gives
$w(B-f+T+i+t)=2^{j+1} w(B-f+e+T+i)$ for unused distinct $i,t$. Thus the asserted relation propagates to size two. For a fixed $B$, any two $j$-sets differing by one letter have the same value by using their common $(j+1)$-set in this relation. This covers $j\le s-2$. For $j=s-1$ the equality of the original $P_i$ and $A_i=1$ gives the common value and the original tight equation gives the last factor.

\textbf{Lorentzian strictness.} In a hollow link at $e,f$ with pivot weight one, equality in (8) at all $t_i=1$ puts
$\sum_{i\in Y}\mathbf e_i-(\sum A_i)\mathbf e_e-(\sum u_i)\mathbf e_f$
in the kernel of the entire link matrix. Indeed the Schur complement is negative semidefinite, so a vanishing quadratic form forces a null vector even in rows omitted from the test. Here $\mathbf e_i$ denotes a coordinate vector.

Choose distinct $f,g\in G$ and pin $j\in Y$ in the tight shortened relation between $X-f+j$ and $Y$. In its link at $e,g$, with pivot one, the entries at $(g,i)$ for $i\ne j$ in $Y$ all equal $c$. Let the sum of the entries at $(e,i)$ be $b>0$, positive by support exchange at $g$ with $j$ pinned. The shortened relation has equal positive products. If its length is at least three, equality above gives equality in (8) at the all-ones test because all the new $A_i$ are $c$. At length two the two $(e,i)$ entries are the original equal $B_i$ in reverse order, so the minimizing two-coordinate test also uses equal fields.

The link must therefore kill $\sum_{i\ne j}\mathbf e_i-(s-1)c\,\mathbf e_e-b\,\mathbf e_g$, with the sum over $Y$. In its row at the omitted $f$, the entries at $i$ equal $c$ by the original calculation with $g$ removed, and those at $e,g$ both equal one. The row evaluates to $-b$. This contradiction proves strictness. Only the full signed Schur inequality was used in this last inference.

\textbf{Testing every field of the original law.} For a homogeneous multiaffine Rayleigh polynomial the exponent drops to two at every length. More generally take disjoint bases $X,Y$ after contraction of common sites and deletion of the exterior. Split $X=E\sqcup F$, with $a=|E|$. For $a$-subsets $T\subseteq Y$ put $A_T=w(F+T)$, $B_T=w(E+Y-T)$. Then for every $z>0$

\[
L\le\left(\sum_T A_T z^T\right)\left(\sum_T B_T z^{-T}\right).
\]

To see this, give $F$ field $t$ and $Y$ field $z$, and take the ratio of the mass with all $E$ present to that with all $E$ absent. Its derivative in log $t$ on the log scale is the difference of the two conditional expected $F$-counts. It is nonpositive. Indeed each of those counts is a sum of single-site expectations. Reveal the members of $E$ one at a time along the all-one branch or along the all-zero branch. Nonpositive pair covariances after each pin make each expectation decrease along the first branch and increase along the second. Both branches have positive mass. At infinity the ratio tends to $w(X)/\sum_T A_Tz^T$, at zero to $\sum_T B_Tz^{-T}/w(Y)$. At $a=1$ minimization gives the square-root sum, by limits if necessary. Length two already forces the exponent two, as witnessed by squared minors of columns $(1,0),(0,1),(1,1),(1,-1)$ with the two equal smaller products. In larger ranks one can append independent rank-one choices.

For $1<a<s-1$ the monomials $z^T$ need not be independently adjustable. This constraint leads to the capacity in the block problem.

\section{All joint ratios at one field}\label{L8p10}

Write $(r)_k=r!/(r-k)!$. Let $f$ be homogeneous Lorentzian of degree $r$, $v$ a base direction and $v_i$ a list of $s\le r$ other directions, all nonnegative. For $I\subseteq[s]$ write
\[
c_I=\frac{(\prod_{i\in I}\partial_{v_i}) f(v)}{(r)_{|I|}} .
\]
Here the product denotes composition of the differential operators followed by evaluation. We work first with all $c_I>0$. The following is a necessary and sufficient condition on the \textbf{whole table} for realization by some such polynomial. At every $I$, on the remaining positions the matrix with diagonal one and off-diagonal entries
\[
1-R_{ij\mid I},\qquad R_{ij\mid I}=\frac{c_I c_{Iij}}{c_{Ii}c_{Ij}}
 \tag{11}
\]
is positive semidefinite. Subscripts denote unions. Thus $R_{ij\mid I}$ is half the squared distance between unit vectors. In particular the square roots satisfy every Ptolemy quartet. Given the ratios alone, also require the identities
$R_{ij\mid I}R_{ik\mid Ij}=R_{ik\mid I}R_{ij\mid Ik}$ for distinct remaining $i,j,k$, with symmetry. These are sufficient to integrate them, starting from any positive empty and singleton values. Build $c_{Ii}/c_I$ by adjoining the members of $I$ in any order and multiplying the corresponding ratios. Adjacent transpositions preserve the result. Symmetry then permits integration of these first differences by the same argument.

For necessity polarize $f$ as a symmetric $r$-linear form. In the link fixing $I$ and $r-|I|-2$ copies of $v$, take the Schur complement at the remaining $v,v$ entry. After positive diagonal scaling this gives (11), initially with diagonal $1-c_I c_{Iii}/c_{Ii}^2\le1$. Increasing that diagonal to one preserves the sign.

For sufficiency the polynomial on a box with one slack variable
\[
P(x,y)=\sum_{I\subseteq[s]} c_I x^I\frac{y^{r-|I|}}{(r-|I|)!} \tag{12}
\]
has M-convex support, since one can exchange differing elements directly or with slack. In each nonzero quadratic derivative with at least two unpinned $x$ directions, the Schur complement at $y$ gives precisely (11) with the sign reversed and with positive diagonal scalings. Derivatives with fewer directions pass by the same test. Thus $P$ is Lorentzian. Multiplication by $r!$ realizes the data at the $y$ axis. In particular \textbf{every single Gram matrix} with diagonal one and off-diagonal entries strictly below one can occur at once at all contexts by restricting the matrix to the remaining positions. Take
\[
c_I=\prod_{\{i,j\}\subseteq I}(1-G_{ij}).
\]
If some $G_{ij}=1$, replace $G$ by $(1-\epsilon)G+\epsilon\,{\rm Id}$ and take limits when only the initial ratios are required. One may polarize the slack variable, making the realizing polynomial multiaffine.

\subsection{A consequence for simultaneous comparisons}

The same criterion applies to nonnegative symmetric multilinear forms on a cone if their restrictions to finite direction lists are Lorentzian. For a graph with nonnegative edge weights $w_{ij}$ the sharp bound for $\prod R_{ij}^{w_{ij}}$ is
\[
\exp\max_{G\succeq0,\ \operatorname{diag}G=1}
        \sum_{ij\ {\rm edge}}w_{ij}\log(1-G_{ij}).
 \tag{13}
\]
Edges are counted once. This is maximization of a concave function over the correlation matrices. For an unweighted edge-transitive $k$-regular graph with $k>0$ and least adjacency eigenvalue $\lambda$, the sharp geometric mean is $1-\lambda/k$. Indeed $\operatorname{Tr}(A G)\ge n\lambda$ and use arithmetic-geometric mean. For equality take the least-eigenspace projector scaled to have diagonal one. To justify the common diagonal, a connected regular edge-transitive graph is either vertex-transitive or bipartite. In the latter case use opposite unit vectors on the two parts. For the former the projector commutes with every automorphism, so its diagonal and edge entries are constant. Disconnected components are isomorphic by edge transitivity, and the same constructions work separately. The dichotomy follows by following the two orbits of an edge's ends when they are distinct. Limits handle repeated vectors.

The complete graph gives $s/(s-1)$, an odd cycle of length $s$ gives $1+\cos(\pi/s)$, and every bipartite graph gives two on all edges. For a triangle the product is at most $27/8$, with simultaneous realization. The graph can involve different events in a single law, since in a multiaffine input at a positive field the ratio is $(r-|I|)/(r-|I|-1)$ times the conditional joint probability divided by the two conditional individual probabilities, given inclusion of $I$. Realizations on the slack axis are approached by positive fields. These conclusions use (11) on the positive entries, with zero cases obtained by limits.

\section{Two arbitrarily large blocks}\label{L8p11}

\begin{theorem}[Two blocks]\label{mixed}
For disjoint sets $E,F$ of directions, $a=|E|$, $b=|F|$, $s=a+b\le r$,
\[
\boxed{c_\varnothing c_{E\cup F}\le 2^{ab} c_E c_F.} \tag{14}
\]
\end{theorem}
\phantomsection\label{proof:mixed}Multiply (11) along the rectangle of all prefixes of fixed orderings of $E,F$. Its $ab$ cells telescope, each costing at most two. Perturb all directions toward a positive direction for zeros. The constant is sharp even with just three directions counting the base. In (12) use
\[
c_I=\epsilon^{\binom{|I\cap E|}2+\binom{|I\cap F|}2}
      (2-\epsilon)^{|I\cap E||I\cap F|},\qquad 0<\epsilon<1.
\]
Every required matrix is a restriction of $\epsilon\,{\rm Id}+(1-\epsilon)uu^\top$, where $u$ takes opposite unit signs on the two groups. Identify each group's variables to obtain two repeated directions. Indeed the mixed derivatives of order $(i,j)$ at the axis acquire the factors $(a)_i(b)_j$ relative to one chosen subset, cancelling in (14). With multiaffine coordinates kept distinct this yields the sharp event inequality
\[
\Pr(E\cup F\subseteq X)\le
 2^{ab}\frac{(r)_{a+b}}{(r)_a(r)_b}\Pr(E\subseteq X)\Pr(F\subseteq X)
\]
for every Lorentzian random $r$-set. Use the inclusion derivatives at a positive field, then approach the slack axis for sharpness.

For $r=s$ with repeated directions this is a reverse Khovanskii–Teissier comparison. For the nef intersection form the corresponding upper factor is $\binom{s}a$ by the reverse inequality in \cite[p.~15]{surv}. Thus the loss allowed by the one-positive-eigenvalue hypotheses alone relative to that geometric bound has sharp supremum $2^{ab}/\binom{s}a$. It already occurs asymptotically in three variables.

\textbf{Rigidity of near equality.} If the positive ratio in (14) is at least $(1-\delta)2^{ab}$, every mixed ratio $R_{ij\mid I}$ for $i\in E$, $j\in F$ satisfies $R\ge2(1-\delta)$, since every cell occurs on a rectangle. Whenever at least one opposite-group direction remains, two directions in the same group have $R\le8\delta$. Indeed their Gram vectors lie within $2\sqrt\delta$ of the negative of the same unit vector, and (11) then gives the estimate. Hence equality is impossible for a positive table if either group contains two positions.

\section{Prescribing an entire block of an exchange}\label{L8p12}

Take disjoint bases $X,Y$ of size $s$ with positive weights in a homogeneous multiaffine Lorentzian polynomial. Contract common elements first if necessary. Write $X=E\sqcup F$ as above with $a,b\ge1$. On the letters of $Y$ define
\[
A(z)=\sum_{|T|=a}w(F\cup T)z^T,\qquad B(z)=\sum_{|U|=b}w(E\cup U)z^U,
\]
\[
L=w(X)w(Y),\quad P_T=w(F\cup T)w(E\cup(Y\setminus T)),\quad
 D=\sum_T P_T,\quad C=\inf_{z>0}\frac{A(z)B(z)}{z^Y}.
\]
Then
\[
L\le\frac{2^{ab}}{\binom{s}a} C . \tag{15}
\]
Apply (14) with base vector $z$ supported on $Y$ and directions the positions of $X$. The factors come from $s!/[(s)_a(s)_b]=1/\binom{s}a$. This gives (15) at every field, hence after minimizing. To see sharpness, in (12) at $r=s$ polarize $y$ on the $s$ positions of $Y$. A term with $|I|=i$ has weight $c_I i!/s!$ on each basis extending $I$ by slack positions. Therefore
\[
\frac{L}{P_T}=\binom{s}a(2-\epsilon)^{ab},\qquad
 \frac{L}{D}=(2-\epsilon)^{ab},\qquad C=\binom{s}a D.
\]
For the last identity minimize by equal fields using Cauchy–Schwarz on the complementary terms. If all $2s$ slots use the same label within each of the three groups this becomes the repeated-direction extremum. For exchangeable samples these inequalities apply on any set of distinct positions by the conditional construction in Section~\ref{pooled}, even with coincident observed labels.

\section{Using each replacement label once}\label{L8p13}

Put $p=a/s$, $h(t)=-t\log t-(1-t)\log(1-t)$ and
\[
J_m(t)=1+2\left(\sqrt{2(m-1)/m}-1\right)t(1-t)\quad (m\ge2),
 \qquad J_1(t)=1 .
\]
Write $K_{a,b}$ for the supremum of $L/D$ over the Lorentzian inputs.

\begin{theorem}[Integral allocations]\label{alloc}
\[
2^{ab}\le K_{a,b}\le
 \frac{2^{ab}}{\binom{s}a}\exp((s-1)h(p))\prod_{m=2}^{s} J_m(p). \tag{16}
\]
Consequently
$\log_2 K_{a,b}=ab+O(ab/s+\log(1+\min(a,b)))$
uniformly, including growing imbalanced blocks. Indeed Stirling bounds give $\exp(s h(p))/\binom{s}a\le C\sqrt{1+ab/s}$. The supremum of $L/\max P_T$ has the same bounds multiplied by $\binom{s}a$, by the examples and $D\le\binom{s}a\max P_T$. For $\min(a,b)=1$ the single-exchange result already gives $K_{a,b}=2^{ab}$.
\end{theorem}

\subsection{Proof of the allocation estimate}

For a polynomial $P$ with nonnegative coefficients write $\operatorname{cap}_v P=\inf_{x>0}P(x)/x^v$. There is a vector $t\in[0,1]^s$ with $\sum t_i=a$ and
\[
C=(\operatorname{cap}_t A)(\operatorname{cap}_{\mathbf1-t}B).
\]
Indeed if $A(z)B(z)/z^Y$ has a positive minimizer, the tilted distributions on the two subsets have complementary marginal vectors by differentiation in log coordinates. Convexity in those coordinates gives the two separate minima at the same point. For completeness in the boundary case minimize $\log A(e^x)+\log B(e^x)-\sum x_i+\eta\|x\|^2$. By (15) the unpenalized function has a finite lower bound. Thus $\eta x\to0$ and its value without the penalty tends to $\log C$. Pass to a convergent subsequence of the two marginal vectors. At each minimizer the log capacities at those two vectors sum to the unpenalized objective plus $2\eta\|x\|^2$. Log capacity is upper semicontinuous as an infimum of affine functions of the exponent. This proves the required lower bound at the limit, and testing the same field in both capacities gives the upper bound.

Start with $A(x)B(y)$ on disjoint variables. At position $i$ extract $\partial_{x_i}+\partial_{y_i}$ and then set both variables to zero. This preserves Lorentzianity and multiaffinity on the remaining variables. The final scalar is $D$. At a step of remaining degree $m$ fix all other variables positive. Its two-variable polynomial has form

\[
\alpha+\beta x+\gamma y+\delta xy,\qquad
 \alpha\delta\le C_m\beta\gamma,\quad C_m=\max(1,2(m-1)/m),
\]
by (14) with one direction in each set, keeping the falling factorials. At $m=1$ there is no quadratic term. For $u=t_i$, $v=1-u$, its capacity at $(u,v)$ is at most
\[
(\beta+\gamma)e^{h(u)}J_m(u).
\]
In fact take $\beta x=\ell u^2$, $\gamma y=\ell v^2$, minimize over $\ell>0$, and use $\alpha\delta\le C_m\beta\gamma$. The resulting upper bound is $\beta^u\gamma^v e^{2h(u)}(u^2+v^2+2\sqrt{C_m}uv)$. Weighted AM–GM proves the claim. Zero cases follow directly. For $u=0,1$ take one variable to zero and the other to infinity in sequence. For $0<u<1$ a zero linear coefficient forces $\alpha\delta=0$, so the infimum is zero by scaling. Hence retaining the coefficient $\beta+\gamma$ loses at most the stated factor at this step, also after minimizing the remaining variables.

At $m=1$ the remaining polynomial is $\beta x+\gamma y$. Its capacity at $(u,1-u)$ is at most $\beta+\gamma$ by evaluating at one. Thus the final step costs one, with no entropy factor.

The order of extraction can be chosen freely. Average the logarithm of the upper bound over a uniform permutation of the positions. Every residual degree $m$ sees a uniform $t_i$. Concavity of $h$ and each $\log J_m$ bounds the mean log loss by $(s-1)h(p)+\sum_{m=2}^s\log J_m(p)$. Some order does at least this well. This proves (16).
For real stable input, (15) improves to $L\le C$ by Section~\ref{L7p5}, and the two-variable inequality improves to $\alpha\delta\le\beta\gamma$ by the Rayleigh property after each extraction. Thus $L\le D\exp((s-1)h(p))$ by omitting the last step again. For an even windable law \cite{wind}, the product weight of two bases is a sum of nonnegative weights on matchings of their disagreements. Each summand is invariant under flipping the two bits of any matched pair in both configurations. For such input $L\le D$ directly. In an invariant matching of two disjoint bases every partner of a position in $X$ lies in $Y$. Flip all partners of $E$ and group the nonnegative matching weights by their partner set. Each sum is bounded by its corresponding $P_T$. This bound is sharp for products of independent rank-one choices with a unique partner set.

\section{Prescribing many blocks}\label{L8p14}
Let $E_1,\ldots,E_k$ partition $X$ with sizes $a_i$. Split $Y$ into an ordered partition of the same sizes. Put
\[
D_k=\sum_{(T_1,\ldots,T_k)}\prod_i w(E_i\cup(Y\setminus T_i)),
 \qquad P_i(z)=\sum_{|T|=a_i} w(E_i\cup(Y\setminus T)) z^T.
\]
Put $M=\sum_{i<j}a_i a_j$, $n_\ell=\#\{i:a_i\ge\ell\}$ and
\[
B=\prod_{\ell=1}^{\max a_i}\frac{n_\ell^{n_\ell}}{n_\ell!\,2^{\binom{n_\ell}2}} ,
 \qquad
 C_k=\inf_{z>0}\sum_{j=0}^k \frac{(k-1)!}{j!}z^{j-k+1}.
\]

\begin{theorem}[Arbitrary partitions]\label{many}
For $k\ge2$ we have $B\le1$, $C_k<4$ and
\begin{align*}
 w(X)w(Y)^{k-1}
 &\le 2^M B\,\frac{s!}{\prod_i(s)_{a_i}}\,
   \inf_{z>0}\frac{\prod_i P_i(z)}{z^Y}\\
 &\le 2^M B\,\frac{s!}{\prod_i(s)_{a_i}} C_k^{s-1} D_k .
\end{align*}
If all $P_i$ are Lorentzian, one may replace $C_k^{s-1}$ by $\min(C_k^{s-1},s^s/s!)$. For real stable input the entire multiplier before the infimum may also be replaced by one.
\end{theorem}

\proofstep{Several directions at the same step}
At a fixed base field compare $c_X c_\varnothing^{k-1}$ with $\prod_i c_{E_i}$ in the notation of (11). Order the directions within each block. Insert the $\ell$th directions of the nonempty remaining blocks in one step. Write $I$ for the earlier directions, $J$ for this new layer and $n=|J|$. At this step
\[
\frac{c_{I\cup J}}{c_I}\le
 \frac{n^n}{n!}\prod_{j\in J}\frac{c_{I+j}}{c_I}.
\]
Indeed apply the tangent inequality for the $n$th root of the degree-$n$ polynomial obtained by fixing $I$ and $s-|I|-n$ further copies of the base in the symmetric form. At the sum of the new directions with weights $t_j>0$ its value is at least $n!c_{I\cup J}\prod t_j$. Its upper bound is $c_I(\sum t_j c_{I+j}/c_I)^n$. Equalize the summands. We use degree $s$ after contracting to the two bases. Compare each singleton ratio with the one conditioned only on earlier members of its own block. Each earlier direction in another block costs at most two by (11). Multiplying counts every cross pair in distinct layers once. Each same-layer factor $n^n/n!$ replaces $2^{\binom n2}$, proving the improvement $B$. The ratio $B$ is at most one since $(1+1/n)^n\le2^n$. Approximation handles zeros. At the field $1/z$ on $Y$ this gives the first inequality after cancelling factorials and powers of the field.

\proofstep{Extracting complementary degrees}
Write $Q_i(x)=x^Y P_i(1/x)$. These polynomials are contractions and restrictions of the input, so their product $Q$ is Lorentzian. Inversion rewrites the infimum as $\operatorname{cap}_{(k-1)\mathbf1} Q$, and $D_k$ is its coefficient of that exponent. Extract power $k-1$ in each variable in turn by differentiation and zero specialization. This preserves Lorentzianity. At any stage, with the remaining variables fixed positive, write the univariate polynomial as $\sum_{j=0}^k d_j x^j$. The sequence $j!d_j$ is log-concave without internal zeros by the homogeneous binary test, grouping all other variables together. Indeed normalizing by the binomial coefficients first gives a log-concave sequence and the falling factorials are themselves log-concave.

At an interior positive index $k-1$, a supporting line to the logarithms gives $j!d_j\le (k-1)!d_{k-1} r^{j-k+1}$ for some $r>0$. Substituting $x=z/r$ gives the cost $C_k$ for this extraction. At an endpoint use a limiting slope, and if the coefficient vanishes the infimum is zero. At the last variable the remaining homogeneous degree is $k-1$, so the last extraction has cost one. Multiplication proves the second bound. Taking $z=2(k-1)$ gives a last term below two, a unit term and a finite tail bounded by $\sum_{i\ge1}2^{-i}=1$.

\proofstep{Extraction at degree one}
If the $P_i$ themselves are Lorentzian, extract degree one in their product instead. In remaining degree $m$, concavity of the $m$th root bounds the specialization $g(x)$ by
$g(0)(1+xg'(0)/(m g(0)))^m$.
Minimizing after division by $x$ gives the cost $(m/(m-1))^{m-1}$, interpreted as one at $m=1$. Use limits at zero coefficients. The product is $s^s/s!$. Stability passes to complements by simultaneous negative inversion and homogeneity.
For real stable input replace the entire prefactor before the infimum by one. Indeed under each field the joint inclusion probability of the $k$ blocks is at most the product of their individual inclusion probabilities by successive conditioning, using Rayleigh after each pin. Give every $X$ variable field $t$ and $Y$ field $1/z$, divide by $t^s$ and let $t$ decrease to zero. For Lorentzian input with singleton blocks the sharp multiplier at the infimum is \textbf{one}. Concavity of $f^{1/s}$ at the $Y$ field $v$ gives $w(X)x^X\le f(v)(\sum_i x_i\partial_i f(v)/(sf(v)))^s$. Minimize over positive $x$ supported on $X$ by making all terms equal. This yields $w(X)f(v)^{s-1}\le\prod_i\partial_i f(v)$. A product of independent choices shows sharpness.

The two extractions have different hypotheses. For instance take two groups of three sites. Inside either group use weight two, across groups weight one. The hollow pair matrix has two positive eigenvalues since its group-constant eigenvalues are $4\pm3$. Its complementary degree-four polynomial is Lorentzian. Indeed each last link uses four sites and is the complementary pair array on those four. The three opposite products are unchanged by complementation there. Their square roots are either all equal or $2,1,1$, which gives at most one positive eigenvalue by the four-site determinant. This example explains why taking complements before applying the degree-one argument would require a further hypothesis.

A second bound, sometimes smaller, follows for any binary tree whose leaves are the prescribed blocks. Multiply the two-block upper bounds for $K_{a,b}$ over its internal splits, using the sharp value when one child is a singleton. Indeed after splitting $X$ into two groups and assigning complementary parts of $Y$ to them, contract the common part of the corresponding mixed basis and $Y$ before splitting each child. Multiply the inequalities and sum over the initial allocation. Every ordered allocation to the leaves occurs once. This also proves positivity of $D_k$ directly.

\Needspace{4\baselineskip}\begin{corollary}[Equal block sizes]\label{equal}
For $k$ blocks of the same size the many-block estimate simplifies to
\[
w(X)w(Y)^{k-1}\le 2^M \frac{s!}{\prod_i(s)_{a_i}}
 \left[C_k\left(\frac{k^k}{k!\,2^{\binom k2}}\right)^{1/k}\right]^s D_k .
\]
The quantity in square brackets is strictly below $e$ for every $k$ and tends to zero as $k\to\infty$.
\end{corollary}

\begin{proof}
Every layer has size $k$. For $k=2$ use $C_2=1+\sqrt2$, and for $k=3$ choosing $z=3$ gives $C_3\le26/9$.
For $k\ge4$ the factor $(k^k/(k!\,2^{\binom k2}))^{1/k}$ decreases. Indeed it is the geometric mean of the successive ratios starting with one, and the ratio at step $j+1$ is $(1+1/j)^j/2^j$, decreasing by differentiation of $j\log(1+1/j)-j\log2$. The fourth root is $6^{-1/4}$ at four, so $C_k<4$ suffices. The limit follows from $k^k/k!\le e^k$.
\end{proof}

\section{A sharp weighted coefficient inequality}\label{prices}

The bound $B C_k^{s-1}$ helps when the blocks have comparable sizes. There is a stronger uniform estimate even if the sizes differ arbitrarily. The point is to keep a separate copy of each site in each group until the moment that site is assigned. We can then give a different weight to each possible missing group. The numbers of times the groups are missing are prescribed in advance.

Write $e_j$ for the elementary symmetric polynomial and put $e_0=1$. For positive $\lambda=(\lambda_1,\ldots,\lambda_k)$ define
\[
\mathcal C(\lambda)=\max_{p_i\ge0,\ \sum p_i=1}\ \inf_{r>0}
 r\sum_{m=0}^k m!\,e_m(\lambda_1p_1,\ldots,\lambda_kp_k)r^{-m}. \tag{17}
\]
The maximum exists by upper semicontinuity. This is homogeneous of degree one in $\lambda$.

\begin{theorem}[One missing index]\label{hole}
Let $H$ be a homogeneous Lorentzian polynomial, multiaffine in $k$ distinguished variables. Fix the other variables at positive values and write the resulting polynomial as $g(x)=\sum_{T\subseteq[k]}d_T x^{[k]\setminus T}$. Then
\[
 \inf_{t>0}\frac{g(t,\ldots,t)}{t^{k-1}}
 \ \le\ \mathcal C(\lambda)\sum_i\frac{d_{\{i\}}}{\lambda_i}. \tag{18}
\]
The constant is optimal, even for multiaffine $H$ of unrestricted degree. For $\lambda_i=1$ it is $C_k$.
\end{theorem}

\begin{proof}
Set $A=d_\varnothing$ and $b_i=d_{\{i\}}$. The separate coefficients satisfy
\[
 A^{m-1}d_T\le m!\prod_{i\in T}b_i,\qquad m=|T|\ge1. \tag{19}
\]
To see this, differentiate in all distinguished variables outside $T$ and take the remaining distinguished variables zero at the base. The tangent inequality used in Theorem~\ref{many} gives
\[
 A d_T^{m-1}\le\frac{m^m}{m!}\prod_{i\in T}d_{T\setminus\{i\}}.
\]
Indeed, in remaining degree $D\ge m$ the conversion from normalized derivatives to ordinary coefficients contributes the additional factor $(D)_m/D^m\le1$. A limit from a positive base handles zeros. For $A>0$ induction gives (19), since $(m^m/m!)((m-1)!)^m=(m!)^{m-1}$.

Put $W=\sum b_i/\lambda_i$. For $AW>0$ set $p_i=b_i/(\lambda_i W)$ and take $t=rW/A$. Equation (19) gives (18) term by term. If $A=0$ let $t$ tend to infinity and use $\mathcal C(\lambda)\ge\max_i\lambda_i$, from a point mass in (17). If $W=0<A$, (19) leaves only the leading term, and $t$ tends to zero.

To see sharpness fix $p$, first with all entries positive, and set $u_i=\lambda_i p_i$. In (12) take degree $D\ge k$ and
\[
 c_I=(k-|I|)!\prod_{i\notin I}u_i.
\]
At each context with $m\ge2$ directions left, the ratio in (11) is $m/(m-1)$. The Gram matrix is that of a regular simplex. Evaluate $D!P(x/D,1)$ and let $D$ tend to infinity. Each coefficient tends to its prescribed $c_I$, since the correction is $(D)_{|I|}/D^{|I|}$. These finitely many relative corrections tend uniformly to one, so the infima have the same limit as for the limiting polynomial. Its ratio in (18) is the infimum in (17) for $p$. Boundary vectors follow by taking limits in the polynomial construction at each $D$, allowing zero coefficients. Polarizing the slack variable gives the multiaffine assertion. For equal unit weights each $e_m$ is maximized by the uniform vector. Putting $z=kr$ in (17) gives $C_k$.
\end{proof}

\begin{theorem}[Weighted allocation]\label{weighted}
Let $Q_i$ be homogeneous multiaffine Lorentzian polynomials of degrees $s-a_i$ on a common set $Y$ of $s$ variables, where $\sum_i a_i=s$. Put $Q=\prod_i Q_i$ and $v=(k-1)\mathbf 1$. Then
\[
 \operatorname{cap}_v Q\le
 \frac{(\max_i\lambda_i)\,\mathcal C(\lambda)^{s-1}}
 {\prod_i\lambda_i^{a_i}}[x^v]Q. \tag{20}
\]
In particular, for independent random subsets with these Lorentzian generating polynomials and total inclusion probability $k-1$ at each site, the probability that their complements form a partition is at least the reciprocal of this factor.
\end{theorem}
\begin{proof}
Begin with the product on disjoint copies of $Y$. At each site, apply the linear functional $\sum b_i/\lambda_i$ in (18) to its $k$ copies. It is the coefficient of $t^{k-1}$ after putting $x_i=\lambda_i t$, divided by $\prod_i\lambda_i$. Nonnegative substitution, differentiation and setting $t=0$ preserve Lorentzianity. Keep the remaining copies separate in the polynomial, but identify them site by site when taking capacity. For every fixed field on the remaining sites, (18) bounds the cost of this step by $\mathcal C(\lambda)$. Taking the infimum over those fields proves the same capacity comparison. At the last site homogeneity leaves only terms of degree $k-1$, so the cost is at most $\max_i\lambda_i$.

In every surviving term group $i$ misses $a_i$ sites. Thus the final scalar is $[x^v]Q/\prod_i\lambda_i^{a_i}$. In the probabilistic case the logarithmic gradient condition makes the all-ones field a minimizer, giving capacity one.
\end{proof}

\begin{corollary}[Arbitrary block sizes]\label{uniform}
In Theorem~\ref{many}, for every partition,
\[
 \boxed{\quad w(X)w(Y)^{k-1}
 \le 2^M\frac{s!}{\prod_i(s)_{a_i}}\ \gamma^{s-1}D_k,\qquad
 2.5048<\gamma<2.505.\quad} \tag{21}
\]
One can take the minimum with the estimates of Theorem~\ref{many} and Corollary~\ref{equal}.
\end{corollary}

\begin{proof}
Order the sizes decreasingly and set
\[
 \lambda_1=1,\qquad \lambda_{j+1}=\left(\frac{j+1}{2j}\right)^j,\quad j\ge1.
\]
The product of the first $n$ weights is $n^n/(n!\,2^{\binom n2})$. Hence $\prod_i\lambda_i^{a_i}=B$. Apply (20) to the $Q_i$ in Theorem~\ref{many}. It remains to calculate (17). For $k=2$ it is $1+\sqrt2$. For every $k\ge3$ it has the same value $\gamma$, as follows.

Write $b=9/16$, $d=8/27$ for the third and fourth weights. Put
\[
 F(r,z)=r+1-z+bz+\frac{(1-z)^2/2+2bz(1-z)}r+
 \frac{3bz(1-z)^2}{2r^2},\qquad
 \gamma=\min_{r>0}\max_{0\le z\le1} F(r,z).
\]
For $p=((1-z)/2,(1-z)/2,z,0,\ldots)$ the expression in (17) is $F$. The maximum in $z$ on $0.85\le r\le0.86$ occurs at the smaller root $z(r)$ of
\[
 81z^2-(108+40r)z+27+4r-14r^2=0,
\]
since the derivative changes sign there and the other root is above one. The maximum is convex in $r$ as a supremum of convex functions. Its derivative $F_r(r,z(r))$ is negative at $0.85$ and positive at $0.86$. Thus the minimizer $r_0$ lies inside this interval, and $r_0$ also minimizes $F(r,z(r_0))$. This gives the lower bound $\gamma$ in (17). For explicit decimal bounds, at $r=0.85$ the maximum is below $2.505$. At $r=0.85146$ its value exceeds $2.504804$ and the derivative has absolute value below $0.000009$. The tangent lower bound on the interval proves the stated precision. All these comparisons follow by substitution of the smaller root.

To bound the other vectors set $x=p_1+p_2$, $y=p_3$, $w=\sum_{i\ge4}p_i$. The expression in (17) equals
\[
 r\int_0^\infty e^{-t}\prod_i(1+\lambda_i p_i t/r)\,dt.
\]
The first two factors have product at most $(1+xt/(2r))^2$. The factors after the third have product at most $\exp(dwt/r)$ since the weights decrease. Integrate at $r=r_0$, writing $R=r(x+y)+(r-d)w$. The desired bound after clearing denominators is
\[
 \gamma R^4-r^2(x+y+w)
 \left[R^3+(x+by)R^2+(x^2/2+2bxy)R+3bx^2y/2\right]\ge0. \tag{22}
\]
The terms free of $w$ give the defining bound on $F(r,y/(x+y))$ by homogeneity. The other ten coefficients are positive. Here are details for checking their signs with rational arithmetic. Replace $\gamma$ by $5/2$ in those terms, put $r=(85+86u)/(100+100u)$ and multiply by $(1+u)^5$. Expanding, the coefficients of $x^{4-j-i}y^i w^j u^h$ are all greater than $1/10$ for $1\le j\le4$, $0\le i\le4-j$ and $0\le h\le5$. This proves (22) throughout the interval and hence (21).
\end{proof}

The sharpness in (18) concerns one extraction. Different sites may have different optimizing fields, and (21) makes no assertion that their individual losses can all be attained at once.

\section{Sharp constants at each remaining degree}\label{finiteloss}

There is a systematic saving in (20). The degree decreases during coefficient extraction, so no step requires the unrestricted constant. For an integer $h\ge0$ put
\[
 \tau_m(h)=\frac{h!(h+1)^m}{(h+m)!},\quad
 \mathcal C_h(\lambda)=\max_{p\ge0,\ \sum p_i=1}\inf_{z>0}
 z\sum_{m=0}^k \tau_m(h)m!\, e_m(\lambda_1p_1,\ldots,\lambda_kp_k) z^{-m}.
\]

\begin{theorem}\label{finiteallocation}
At total degree $k+h$ the best constant in (18) is $\mathcal C_h(\lambda)$. In particular (20) holds with the numerator replaced by
\[
 \left(\max_i\lambda_i\right)
 \prod_{j=2}^{s}\mathcal C_{(k-1)j-k}(\lambda).
\]
For every $k\ge2$ this gives, with the same $\gamma$ as in (21),
\[
 w(X)w(Y)^{k-1}
 \le 2^M\frac{s!}{\prod_i(s)_{a_i}}\,
 \gamma^{s-1}((s+1)/2)^{-1/(4(k-1))}D_k .
\]
\end{theorem}
\phantomsection\label{proof:finiteallocation}\begin{proof}
Keep the falling factorial in the proof of (19). The differentiated degree is $h+m$, so
\[
 A d_T^{m-1}\le\frac{m^m}{m!}
 \frac{(h+m)_m}{(h+m)^m}\prod_{i\in T}d_{T-i}.
\]
Induction gives $A^{m-1}d_T\le m!\tau_m(h)\prod_{i\in T}b_i$. The substitution in (18) proves the upper bound. For equality use (12) with degree $k+h$ and
$c_I=(k-|I|)!\prod_{i\notin I}u_i$ as before. At unit slack, divide the polynomial by its full coefficient. Its coefficient missing $T$ is
$m!h!\prod_{i\in T}u_i/(h+m)!$. Choose $u_i=(h+1)\lambda_i p_i$. The weighted sum of the singly missing coefficients is one. This realizes the inner infimum for every $p$, including the boundary by coefficientwise closure. With $j$ sites left in the allocation, the degree is $(k-1)j$, giving the stated product.

For the weights of Corollary~\ref{uniform}, write $C=\mathcal C(\lambda)>2$. At fixed $p$ with at least two positive entries, evaluate the corrected expression at the uncorrected minimizer. Write $L$ for that uncorrected minimum and $u_m$ for its summands, including $u_0=z$ and $u_1\le1$. Stationarity gives $u_0=\sum_{m\ge2}(m-1)u_m$. Since
\[
 1-\tau_m(h)\ge\frac{m-1}{h+m},
\]
the saving is at least $u_0/(h+k)\ge (L-1)/(2(h+k))$. The corrected value is at most $C-(C-1)/(2(h+k))$, also for a point mass. Hence the factor gained is at most $1-1/(4(h+k))$. Use $h+k=(k-1)j$ and $\sum_{j=2}^s 1/j\ge\log((s+1)/2)$, then cancel the weight product as in Corollary~\ref{uniform}.
\end{proof}

For two groups the corrected local constant with unit weights is $1+\sqrt{2(h+1)/(h+2)}$. This follows by maximizing $p_1p_2$ and minimizing the resulting sum of a linear and a reciprocal term. Thus even for the last nontrivial site the earlier degree-free estimate leaves a strict gap.

\section{Conditional allocations of repeated samples}\label{pooled}

Let an exchangeable $d$-tuple in a standard Borel space have a Lorentzian count polynomial on every finite measurable partition. Pool $R$ independent copies in uniform random order and condition on the resulting list of $N=Rd$ labelled positions. The posterior law of the original groups is proportional to products of one common multiaffine Lorentzian array on the positions. Consequently the preceding estimates, including the count of positive alternatives and the strictness statement of Section~\ref{L7p5}, apply conditionally to two groups after the other groups are fixed.

For a finite colouring the coefficient on a $d$-set is the ordered probability of its list of colours. Substitution of the sums of slots of each colour into the count polynomial and deletion of nonsquarefree terms gives these coefficients times $d!$. Truncation preserves Lorentzianity by the quadratic criterion, since it removes nonnegative diagonal terms and restricts the support to a box. Bayes' formula gives the product law. Independent stochastic marking preserves the hypothesis by nonnegative substitution for simple marking kernels and approximation for measurable kernels.

Tilt the common array by positive fields, which cancel over partitions. In the limit one can balance each inclusion probability at $1/R$. Indeed this vector is the average of the basis indicators in any positive partition. Expose its minimal face in the support polytope by a linear functional. Taking the field to infinity along that functional retains every positive partition, since its average lies in the face. On the face, minimizing log partition minus the prescribed linear functional modulo the directions constant on that face is coercive by relative interior. A minimizer gives the required balance.

Normalize the balanced polynomial $f$ at one. Then $f^R$ has capacity one at $\mathbf1$ by convexity in logarithmic coordinates. The degree-one extraction above gives a probability of partition at least $N!/N^N$. As finite partitions increase to generate the Borel sets, the posterior probabilities converge almost surely by martingale convergence. A convergent subsequence of the balanced finite arrays now gives the representation, because its denominator stays positive. All conclusions are pointwise on this probability-one event. A measurable choice, if desired, follows by successively subdividing the compact space of balanced arrays into closed boxes and selecting the first meeting the posterior fibre. Images of compact boxes under the continuous posterior map are compact.

\section{Universal rules for changing the basis weights}\label{entrywise}

We can now ask the converse question. Could a different function of the weights improve the exchange exponent? Allow several inputs on the same matroid. Apply a fixed positive function $\Phi:(0,\infty)^l\to(0,\infty)$ to their coefficients separately at each basis, keeping nonbases zero. No continuity or monotonicity is assumed.

\begin{theorem}\label{universal}
Suppose the rule takes every collection of Lorentzian inputs, or every collection of weak $\mathbb T_q$ inputs, to weak $\mathbb T_t$ weights for some finite $t>0$, on all matroids of rank two. Then $\Phi$ is constant or
\[
                         \Phi(x)=C x_a^\theta,\qquad C,\theta>0 .
\]
The following restrictions for a nonconstant rule are necessary and sufficient. For strong output in the table we require every rank through $s\ge2$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Input & Output & Restriction\\
\midrule
Lorentzian & Lorentzian & $\theta\le1$\\
Lorentzian & weak $\mathbb T_t$ & $t\ge2\theta$\\
Lorentzian & strong $\mathbb T_t$ & $t\ge(1+b_s)\theta$\\
weak $\mathbb T_q$ & weak $\mathbb T_t$ & $t\ge q\theta$\\
weak $\mathbb T_q$ & strong $\mathbb T_t$ & $t\ge q b_s\theta$\\
strong $\mathbb T_q$ & strong $\mathbb T_t$ & $t\ge q\theta$\\
\bottomrule
\end{tabular}
\end{center}
No nonconstant rule takes all strong $\mathbb T_q$ inputs to Lorentzian weights, even in rank two with unbounded ground set.
\end{theorem}
\begin{proof}
On two parallel classes of size two, take the four cross entries in each input to be the entries of a rank-one rectangle. The two surviving products must agree in the output. Taking the entries to be $xy,x,y,\one$ coordinatewise gives
$\Phi(xy)\Phi(\one)=\Phi(x)\Phi(y)$.

For a single argument, prescribe the products of opposite pairs on four sites to be $z,1,1$. This can be done by changing a single edge from one to $z$. The input is Lorentzian throughout $0<z\le1$, by the Schur complement or by its determinant $z(z-4)$ and the inertia of a three-site submatrix. It is also weak and strong at every $q>0$. The output inequality bounds the corresponding normalized factor by $2^t$ throughout this interval. The logarithm of the factor at $e^x$ is additive and bounded above for $x\le0$, hence linear with nonnegative slope. Thus the rule is a monomial.

To exclude two positive powers, take two different pairings of the four sites. In each of two inputs reduce one edge of its pairing to $\epsilon$. In the output two products tend to zero while the third stays positive. The weak test fails. For a single power the sharp weak and strong restrictions now follow from Theorem~\ref{exchange} and the length-two examples. For strong input at every rank use the original strong inequalities and monotonicity.

For the Lorentzian target, a rank-two hollow matrix with one positive eigenvalue becomes, after positive diagonal scaling and removal of loops, $1-\langle u_i,u_j\rangle$ for unit vectors, by subtracting the negative spectral part from the Perron term. Powers at most one preserve the sign by the binomial series for $1-(1-x)^\theta$. Apply this at every quadratic link. An opposite product four against one and one forces $\theta\le1$. Finally split $2n$ sites into two groups of $n$. Give cross pairs weight one and internal pairs $2^{q/2}$. Every quartet passes at $q$. After powering, the eigenvalue on the group difference is $(n-1)2^{q\theta/2}-n$, positive for large $n$. This proves the last assertion.
\end{proof}

\begin{corollary}[Different rules at different bases]\label{labelled}
Fix $2\le r\le n-2$. For each $r$-set $B$ of an $n$-element ground set allow a different positive function $\Phi_B$ of the $l$ coefficients at $B$. Use the same functions on every rank-$r$ matroid on these labels and keep the common support. For any input and output classes in the table, every preserving family has the form
\[
             \Phi_B(x)=C\left(\prod_{i\in B}z_i\right)x_a^\theta ,
             \qquad C,z_i>0,\quad\theta\ge0 .
\]
At $\theta=0$ the choice of $a$ is immaterial. At positive $\theta$ the table is sharp with $s=\min(r,n-r)$. In the first row one may replace the Lorentzian condition on either side, or both, by the following operational condition. Under every field, reporting one uniform label retains at most $1/r$ of relative entropy against every alternative law of the basis.
\end{corollary}
\phantomsection\label{proof:labelled}\begin{proof}
Fix $r-2$ coloops $U$, two parallel pairs on four other elements and loops elsewhere. On the four bases write the arguments in a rank-one rectangle. At all arguments equal to one the four constants $c_B=\Phi_B(\one)$ must themselves form a rank-one rectangle. Varying the parallel pairs gives
\[
 c_{Uij}c_{Ukl}=c_{Uik}c_{Ujl}=c_{Uil}c_{Ujk}
\]
for all four distinct sites outside $U$. Thus the ratio $c_{A+i}/c_{A+j}$ is independent of the $(r-1)$-set $A$ avoiding $i,j$, by single replacements. A common $A$ avoiding a third site gives the cocycle identity for these ratios. They are $z_i/z_j$, which proves the claimed form of $c_B$ by basis connectivity of the uniform matroid.

After division by these constants, vary just one row of the rectangle, putting the same vector $x$ at its two entries and ones elsewhere. The two normalized functions on that row agree. Every adjacent pair of $r$-sets lies in such a row since $n\ge r+2$. All normalized functions therefore coincide. The four-site argument of Theorem~\ref{universal} applies after adjoining the coloops. Every pair of bases has at most $s$ elements on either side after removing the intersection, and the sharp examples on $2s$ sites extend by adjoining coloops and loops. Strong input in the last row already has the sharp four-site test by taking $q$th powers of a quartet with products $2,1,1$. For zero power each support gives its unweighted matroid polynomial up to fields.

For the last assertion let $G$ be the field-normalized basis polynomial, let $p$ be its one-label distribution and let $N$ be its indicator vector. Linearizing the entropy test at density one in the direction $f\cdot N-\E(f\cdot N)$ and projecting the reported value onto $f$ gives
\[
               \operatorname{Var}(f\cdot N)\le r\operatorname{Var}_p f ,
\]
since the corresponding covariance is $\operatorname{Var}(f\cdot N)/r$. Holding in all fields, this is the Hessian test for log-concavity of $G$, by centring. For a multiaffine polynomial sending the variables of a fixed independent set to infinity together and dividing by their product recovers its coordinate derivative. Thus all nonzero coordinate derivatives are log-concave. In degree two this forces at most one positive eigenvalue by restricting the Hessian to the kernel of the gradient. The support is already matroidal. Conversely a Lorentzian polynomial is log-concave, hence $G^{1/r}$ is concave by homogeneity. Its tangent at $\one$ gives $G(x)\le(p\cdot x)^r$. Apply the divergence variational formula to $f\cdot N$ with $x_i=e^{f_i}$ and optimize $f$ to recover the stated entropy contraction.
\end{proof}

\section{An open question}
The capacity comparison in (15) allows fractional allocations. The integral comparison in (16) still pays for using each replacement site once. Equality in the two-block derivative estimate concentrates the Gram vectors near two antipodes, which suggests that these losses cannot be maximal simultaneously.
\begin{question}\label{best}
Does $K_{a,b}=2^{ab}$ hold for all positive block sizes?
\end{question}

\end{document}